\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{microtype,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\hypersetup{
  pdftitle={Exact minimum-cost arborescences under a single arc failure},
  pdfauthor={Yilin Liu},
  pdfkeywords={minimum-cost arborescences, single-arc failures,
    fault-tolerant sparsification, distance preservers, weighted matroid intersection}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\dist}{\mathop{\rm dist}}
\newcommand{\DP}{\mathsf{D}}
\newcommand{\AP}{\mathsf{A}}
\allowdisplaybreaks[1]

\title{Exact minimum-cost arborescences\\under a single arc failure}
\author{Yilin Liu}
\date{19 November 2026}

\begin{document}
\makeatletter
\begin{center}
{\LARGE\bfseries\parbox{.99\linewidth}{\centering\@title}\par}
\vspace{.8em}
{\large\@author\par}
\vspace{.4em}
{\small\@date\par}
\end{center}
\makeatother

\begin{abstract}
Every rooted weighted digraph on \(n\) vertices has a subgraph with
\(O(n^{3/2})\) arcs that contains a minimum-cost spanning arborescence
after any feasible single arc deletion, answering a question of Dey
and Kavitha. An oracle of the same size reports an optimal arborescence
or a shortest list of arc replacements in time linear in the output. The
construction uses shortest cycles in a weighted matroid exchange
graph and admits deterministic subcubic preprocessing on simple
digraphs. A reduction from directed distance preservation gives an
\(\Omega(n^{4/3}\log n)\)-bit lower bound for reporting on simple
digraphs with input arc identifiers, even with constant per-query error.
\end{abstract}

\section{Introduction}

Let \(G=(V,E)\) be a directed multigraph with root \(r\), \(n\) vertices,
\(m\) arcs, and a distinct identifier for each arc. A spanning
arborescence is a directed spanning tree reaching every vertex from
\(r\). For fixed arc costs, an exact \emph{preserver} is a subgraph
\(H\subseteq G\) such that \(H-F\) contains a minimum-cost arborescence
of \(G-F\) whenever one exists, for every allowed failure set \(F\),
including the empty set. Queries are independent.

Dey and Kavitha~\cite[Theorem~1.1 and Section~5]{dey-kavitha} give
\(O(n^{3/2})\)-arc preservers for factor-two approximation and ask for
sparse exact preservers. We obtain exact preservation at the same size
and preprocessing bounds and report optimal arborescences in linear time.

\begin{theorem}[Arborescence preservation]\label{thm:arbo}
For real costs, one can deterministically construct an exact
single-arc-failure preserver of \(O(n^{3/2})\) arcs and an oracle of
\(O(n^{3/2})\) records. The oracle reports an optimum arborescence
or infeasibility in \(O(n)\) time. For a feasible query, it can
report the additions and deletions relative to a fixed initial
optimum in \(O(1+t)\) time, where \(t\) is the fewest replacements
among minimum-cost answers. Preprocessing takes
\[
  O\!\left(n+m+\min\{mn+n^2\log(2n),\,
       mn\alpha(n)+n^2\log\log(4n),\,n^{2.9929729}\}\right)
\]
operations, where \(\alpha\) is the inverse Ackermann function
and \(\log^*\) is the iterated logarithm.
For polynomially bounded integer costs the first two terms in the
minimum become \(mn+n^2\log^*(2n)\) and \(mn\alpha(n)\).
The preserver itself can be constructed in
\(O(n+m+\min\{mn,n^{2.9929729}\})\) time.
\end{theorem}

We count exact cost operations and word-RAM operations with
multiplication and division. Each identifier fits one word.
For rational costs the bit complexity is polynomial.
Root reachability detects initial infeasibility. At \(n=1\) use
the empty arborescence. Discard loops and arcs into \(r\).

The reduction applies to two matroids on a common ground set \(E\).

\begin{samepage}
\begin{theorem}[Weighted matroid intersection]\label{thm:matroid}
Given a minimum-cost common independent set of cardinality \(k\ge1\),
one can deterministically retain \(O(k^{3/2})\) elements preserving
the optimum at cardinality \(k\) before and after every single-element
deletion. An oracle of \(O(k^{3/2})\) records reports an optimum
or infeasibility in \(O(k)\) time. Preprocessing uses \(O(|E|k)\)
independence tests and \(O(|E|k^2)\) further operations.
At \(k=0\) return the empty set.
\end{theorem}
\end{samepage}

\section{Exact replacements from exchange cycles}\label{sec:exchange}

Truncate the matroids \(M_1,M_2\) to rank \(k\) and fix a minimum-cost
common basis \(B\). Write \(c(B)=\sum_{e\in B}c(e)\).
The exchange graph has vertex set \(B\). For \(e\notin B\)
and \(a,b\in B\), it contains an arc \(a\to b\) labeled by \(e\) if
\(B-a+e\) is a basis of \(M_1\) and \(B-b+e\) is a basis of \(M_2\).
The arc has length \(\ell(a,b;e)=(c(e)-c(a),1)\). Lengths are added
coordinatewise and compared lexicographically. Loops are allowed.

\begin{lemma}[Exchange cycles]\label{lem:exchange}
Every directed cycle has positive length. For \(f\in B\), a common
basis avoiding \(f\) exists exactly when a directed cycle through
\(f\) exists. A shortest such cycle has distinct labels and replacing
its vertices in \(B\) by its labels gives a minimum-cost common basis
avoiding \(f\) with the fewest outside elements. Conversely, the
exchange bijections from any such basis produce a single shortest
cycle through \(f\).
\end{lemma}

\begin{proof}
For a simple cycle \(C\) of \(t\) arcs and \(0<\eta\le 1/t\), form
\[
   x=(1-t\eta)\mathbf 1_B
      +\eta\sum_{a\to b\ {\rm in}\ C}\mathbf 1_{B-a+e},
\]
where \(e\) labels the corresponding arc. Replacing \(B-a+e\) by
\(B-b+e\) leaves \(x\) unchanged, since the heads and tails form the
same multiset. Thus \(x\) lies in both base polytopes and is a convex
combination of common-basis indicators by matroid
intersection~\cite{edmonds-polytope}.

Set
\[
  \Delta(x)=\left(c\cdot x-c(B),\,\sum_{e\notin B}x_e\right).
\]
On every common basis this objective is lexicographically nonnegative.
Since \(\Delta(x)=\eta\ell(C)\), the cost coordinate of \(\ell(C)\)
is nonnegative. Its second coordinate is \(t>0\).

If \(f\in V(C)\), then \(x_f=1-\eta\), so the bases avoiding \(f\)
in the combination have total coefficient \(\eta\). At least one
has objective at most \(\ell(C)\), because the remaining bases have
nonnegative objective. Every basis in the combination retains
\(B\setminus V(C)\) and draws its outside elements from the labels of
\(C\), by the coordinates of \(x\) equal to one and zero.

Conversely, let \(J\) be a common basis avoiding \(f\). For each
matroid there is a bijection \(e\mapsto a_i(e)\) from \(J\setminus B\)
to \(B\setminus J\) with \(B-a_i(e)+e\) a basis. Indeed, after
contracting \(B\cap J\), the exchange neighbors of any subset of the
remaining elements of \(J\) span that subset by fundamental circuits.
The rank inequality gives Hall's condition. The arcs
\(a_1(e)\to a_2(e)\) labeled by \(e\) form vertex-disjoint cycles of
total length \(\Delta(\mathbf 1_J)\). Positivity makes the cycle
through \(f\) no longer than this total, with strict inequality if
another cycle occurs.

Hence the shortest cycle length equals the minimum replacement
objective. On a shortest \(t\)-arc cycle the supported optimum must
use \(t\) outside elements, forcing all \(t\) labels to be distinct
and used. For a minimizing \(J\), the strict inequality above is
impossible, so its bijections produce a single shortest cycle.
\end{proof}

Keeping one cheapest arc per ordered pair leaves shortest cycle
lengths unchanged. We use this compression when building the exchange
graph explicitly.

\pagebreak
\section{Sparsifying the replacement paths}\label{sec:paths}

Split each exchange vertex \(a\) into \(a^-\) and \(a^+\), joined by
a zero-length arc \(a^-\to a^+\). Replace \(a\to b\) by
\(a^+\to b^-\), keeping its length and label. A simple path from
\(f^+\) to \(f^-\) represents a cycle through \(f\).
Every nonempty cycle in the split graph has positive length.

\begin{lemma}[Path storage]\label{lem:report}
Suppose every directed cycle in an \(N\)-vertex digraph has
positive length. Given one shortest path for each of \(p\le N\)
finite demands, one can select at most \(O(\sqrt p)\) vertices
and designate some paths for explicit storage in \(O(Np)\) time
when \(p\ge1\). The explicit paths and the shortest-path trees to
and from these vertices use \(O(N\sqrt p)\) arcs and records.
They report a shortest demand path in time linear in its length
plus one. For \(p=0\) no records are needed.
\end{lemma}

\begin{proof}
Use the short-path and hub construction~\cite{coppersmith-elkin,bodwin}.
A phase with \(q\) remaining demands stores their paths of at most
\(L=\lceil N/\sqrt q\rceil\) arcs. Greedily select
\(\lceil N/L\rceil\) vertices, or stop when all longer paths are
hit. Each choice hits at least an \(L/N\) fraction of the unhit
longer paths, so at most \(q\exp(-1)\) demands remain. The phase
stores \(O(qL+N^2/L+N)=O(N\sqrt q)\) arcs and records and selects
\(O(\sqrt q)\) vertices. Sum over the phases.

Each hit demand points to a selected vertex on its path. Concatenating
a shortest path into that vertex and one out of it preserves the
distance. A repeated vertex would yield a strictly positive cycle,
so the concatenation is simple. Follow the two trees and reverse only
the portion read backwards.

Maintain an incidence list for each vertex and place vertices in
buckets indexed by their counts of unhit paths. Counts only decrease.
A path's first hit decrements its incidences in constant time each,
and a maximum-count pointer scans at most \(q+1\) buckets in a phase.
The total incidence and initialization costs are \(O(Np)\).
\end{proof}

Apply Lemma~\ref{lem:report} to the finite demands \((f^+,f^-)\).
The preserver contains \(B\) and the original labels of the stored
arcs. Store the identifiers of \(B\) in a deterministic static
dictionary with constant lookup time, built in \(O(k^{3/2})\)
time and linear space~\cite{ruzic}. Return \(B\) or the empty change
list for no failure or an absent identifier. For \(f\in B\), an infinite
distance signals infeasibility. A path with \(t\) labeled arcs has
\(2t-1\) arcs. The labels give the additions and their tails give
the deletions. Lemma~\ref{lem:exchange} gives the minimum change count.
To report the full basis, scan \(B\) with the deletions marked and
append the additions.

For Theorem~\ref{thm:matroid}, enumerate both exchange lists of
each outside element in \(O(|E|k)\) independence tests. Updating the
cheapest arc for each eligible pair costs \(O(|E|k^2)\) operations.
Dense all-pairs shortest paths and their trees take \(O(k^3)\) time,
absorbed since \(k\le |E|\). Choosing a tight predecessor or successor
at each reachable vertex gives a tree, since cycles have positive length.

\section{Preprocessing for arborescences}\label{sec:arbo}

Use the graphic matroid on the underlying undirected multigraph and
the partition matroid with capacity one per nonroot head. A common
independent set of size \(n-1\) is a spanning tree with one incoming
arc per nonroot vertex, hence a rooted arborescence. Fix an optimum
\(T\) with arc \(b_v\) entering \(v\). Each non-tree arc \(e=(u,v)\)
gives a transition \(a\to b_v\) for each edge \(a\) of the undirected
tree path \(P_T(u,v)\).

Compute \(T\) by Gabow, Galil, Spencer, and Tarjan's implementation of
Edmonds' algorithm~\cite[Section~3]{ggst}. It takes \(O(m+n\log(2n))\)
time using comparisons and additive cost updates. A tail-indexed array
retains the cheapest arc per ordered pair in a sweep by head. Cost-zero
dummy arcs into \(r\) give strongly connected input to the algorithm.

\pagebreak
\subsection{Exchange graph representation}

\paragraph{Path blocks.}
Subdivide \(T\), placing an edge atom at each midpoint and the empty
set at each original vertex. Apply Alon and Schieber's tree path
algorithm~\cite[Section~3]{alon-schieber} with set union. Represent
each nonempty preprocessing product by a block with zero-length arcs
from its nonempty operands. Traversing the temporary gates of a query
gives stored blocks whose union is the queried path. Connect each
exchange copy \(a^+\) to its singleton block with length \((-c(a),0)\).
For each non-tree arc \(e=(u,v)\), connect the blocks for \(P_T(u,v)\)
to \(b_v^-\) with length \((c(e),1)\) and label \(e\).
Keep the zero-length arcs \(a^-\to a^+\).

The linear-space scheme with \(O(\alpha(n))\) query time gives
\(N=O(n)\) vertices and \(A=O(n+m\alpha(n))\) arcs. With \(k=4\),
the constant-query scheme gives \(N=O(n\log^*(2n))\) and
\(A=O(m+n\log^*(2n))\). Either graph takes \(O(N+A)\) time to build.
The tree edges that reach a block are exactly its atoms. Thus walks
between exchange copies project to walks of equal length in the
split exchange graph, and split-graph walks lift to the block graph.

\paragraph{Potentials.}
Record the minimum entering cost \(y_S\) subtracted from each
component \(S\) when it is merged into a contracted cycle. The
algorithm ends with one component, and the sets \(S\) are laminar.
Subtractions are nonnegative for nonsingletons, whose entering arcs
have nonnegative residual
costs at formation. An arc's residual cost freezes at the first
contraction containing both endpoints. During contraction,
parallel arcs discarded earlier have residual cost at least
that of their retained representative. Thus for every \(e=(u,v)\),
\[
 c(e)-p_v\ \ge\ -\sum_{S\supseteq\{u,v\}}y_S,
 \qquad p_v=\sum_{S\ni v}y_S .
\]
The arcs retained in \(T\) freeze at zero, so they attain equality.
Expansion keeps \(T[S]\) connected by dropping one arc of each
contracted cycle. If \(a\) lies on \(P_T(u,v)\), every component
containing \(u,v\) contains both endpoints of \(a\). Therefore
\(c(e)-p_v\ge c(a)-p_{\mathrm{head}(a)}\).
Use potential \(p_{\mathrm{head}(a)}\) on both copies of \(a\)
and \(\min_{a\in Q}(p_{\mathrm{head}(a)}-c(a))\) on block \(Q\).
All reduced lengths are lexicographically nonnegative. One traversal
of the contraction hierarchy and a sweep of the block DAG compute
these potentials in \(O(n+N)\) time.

\subsection{Sparse preprocessing}\label{sec:sparse}

\paragraph{Demand paths.}
Test reachability in \(G-f\) for each \(f\in T\). On feasible
instances minimize \((c(e),\mathbf 1[e\notin T])\) to obtain \(J\)
in \(O(m+n\log(2n))\) time, retaining the cheapest surviving arc per
ordered pair under these costs.

The partition exchanges match arcs by head. For the graphic
bijection, maintain a tree \(S\) initially equal to \(J\), with
fixed edges \(F=T\cap J\). Process edges \(a=(p,x)\in T\setminus J\)
in postorder of \(T\). The \(F\)-component of \(x\) is its descendant
subtree in \(T\), since all missing edges below \(x\) have been processed.
Choose the first edge \(e\notin F\) on the \(x\)-to-\(p\) path of \(S\).
It crosses the cut of \(a\) in \(T\), so \(T-a+e\) is a tree.
Match \(a\) to \(e\), replace \(e\) by \(a\) in \(S\), and add
\(a\) to \(F\). Each removed edge is a distinct member of \(J\setminus T\).
A link-cut tree~\cite{sleator-tarjan} supports the search and swap in
\(O(\log(2n))\) amortized time. Expose the path, descend using a subtree
flag for nonfixed edges, and splay the edge found.

Lemma~\ref{lem:exchange} turns the two bijections for \(J\) into a
shortest demand path. All demand paths take \(O(mn+n^2\log(2n))\)
time, and Lemma~\ref{lem:report} selects \(O(\sqrt n)\) vertices.
Run Dijkstra with Fibonacci heaps~\cite{fredman-tarjan} in both
directions from those vertices in the reweighted block graph with
constant-time path queries.
Contract each tree's block portions to labeled transitions. A traversal
tracks the nearest exchange copy and the intervening label, leaving
\(O(n)\) records in \(O(N)\) time. All selected trees take
\(O(\sqrt n\,(A+N\log(2N)))\) time, within the same bound.

\pagebreak[3]
\paragraph{Distance computation.}
Compute the demand paths and selected trees from distances in a block
graph. Append a hop coordinate of one to each reduced length and
add a directed cycle of arcs with length \((1+NC_{\max},0,1)\), where
\(C_{\max}\) is the largest reduced cost coordinate.
Merge parallel arcs in \(O(N+A)\) time. Pettie's
comparison-addition algorithm~\cite{pettie} on the linear-size
graph takes \(O(nA+n^2\log\log(4n))\) time. Coordinatewise additions
and lexicographic comparisons implement the infinitesimal tie break.
Below the added cost threshold, the first two coordinates give the
reweighted distances. Tight-arc scans and contraction recover paths
and trees within the same time.

For integer costs, pack a length \((a,b,1)\) as
\((N+1)^2a+(N+1)b+1\). This preserves the order of simple paths,
whose lengths use at most \(N-1\) arcs. If \(|c(e)|\le C\),
singleton subtractions have magnitude at most \(C\) and each
nonsingleton subtraction is at most \(2C\). Thus polynomial input
costs give polynomial packed lengths. Orlin and V\'egh~\cite{orlin-vegh}
spend \(O(A\sqrt N\log(2N))\) time on preprocessing and \(O(A)\)
per source. Run from the exchange copies in both directions.
For either block graph this costs \(O(nA)\), giving the two integer
bounds.

\subsection{Dense preprocessing}\label{sec:dense}

For each head \(v\ne r\), root the undirected tree \(T\) at \(v\).
At \(u\), place the cheapest non-tree arc from \(u\) to \(v\), if any.
For an edge \(a\), the candidate tails for \(a\to b_v\) form the
subtree cut off from \(v\) by \(a\). A bottom-up pass finds the
cheapest arc for each transition. Grouping by head gives the
compressed graph in \(O(m+n^2)\) time. Dense all-pairs shortest paths
with witnesses and Lemma~\ref{lem:report} give \(O(m+n^3)\) time.

\paragraph{Subcubic multiplication.}
The min-plus algorithm of Essayag and Zabokritskiy~\cite[Theorem~1.1]{essayag-zabokritskiy}
extends to lexicographic lengths and returns minimizing indices.
For input pairs \(A_{ih}, B_{hj}\), compare candidates \(h,q\) via
\[
  (A_{ih}-A_{iq},\,h-q)<(B_{qj}-B_{hj},\,0).
\]
This orders the sums lexicographically by cost, count and index.
The sorted keys supply the rank and counting interfaces of
their Sections~2 and~5 with \(O(\log N)\)-bit integer coordinates.
Their final minimization identifies the winning index and length pair.

Min-plus squaring gives the lexicographic distance matrix \(D\),
using zero diagonal entries to allow shorter walks. For the arc
matrix \(W\) of the \(N\)-vertex split exchange graph, \(W\star D\) and
\(D\star W\) give first and last hops for finite distances between
distinct vertices. Encode absent entries of \(W\) and infinite
distances in \(D\) by \(((4N+1)U,0)\), where \(U\ge1\) bounds the
absolute cost coordinates in \(W\). A walk with such an entry and
at most \(2N\) steps costs more than \(NU\), which bounds all finite
shortest simple path costs. The same threshold separates the outputs
of the witness products. Cycle positivity makes the selected hops
form shortest-path trees.
The squarings and witness products retain the cited time exponent,
giving \(O(m+n^{2.9929729})\) preprocessing for real costs.

To construct the preserver alone, return \(G\) when \(m\le n^{3/2}\).
For larger \(m\), the first sparse bound is \(O(mn)\).

\section{Size equivalence and lower bounds}\label{sec:lower}

Let \(\DP(N,p)\) be the worst-case minimum size of a subgraph
preserving exact distances for at most \(p\) designated ordered
pairs in an \(N\)-vertex digraph with nonnegative real weights.
Let \(\AP(n)\) be the worst-case minimum size of a single-failure
arborescence preserver with real costs.

\begin{theorem}[Equivalence of preserver sizes]\label{thm:equiv}
For \(n\ge2\) and \(N,p\ge1\),
\[
 \AP(n)\le n-1+\DP(2n-2,n-1),\qquad
 \DP(N,p)\le \AP(N+p+1).
\]
\end{theorem}

\begin{proof}
For the first inequality, use the compressed split exchange graph. The
simple paths form a finite set, so \((a,b)\mapsto a+\varepsilon b\)
preserves their order for sufficiently small \(\varepsilon>0\).
Cycles stay positive, and a shortest-path potential makes the
scalar weights nonnegative. Retain the labels in a distance
preserver for the \(n-1\) demand pairs, together with \(T\).
The empty subgraph suffices when the initial instance is infeasible.

For the reverse inequality, adapt the backbone
construction of~\cite{bgpvw}. For the \(q\le p\) finite demands
\((s_i,t_i)\), add a disjoint zero-cost path \(x_0\to\cdots\to x_q\).
Choose \(M\) larger than the cost of any simple path in the
original graph. Add \(x_{i-1}\to s_i\) of cost \((q+1-i)M\)
and \(t_i\to x_i\) of cost \(iM\).

When \(x_{i-1}\to x_i\) fails, an \(x_0\)-to-\(x_q\) path must
make an excursion from \(x_{a-1}\) to \(x_b\) through the original
graph, with \(a\le i\le b\). Its connectors cost \((q+1+b-a)M\).
Each further excursion costs at least \(2M\). Thus any path of
cost below \((q+2)M\) uses just the \(i\)-th pair of connectors.
The minimum is \((q+1)M+\dist(s_i,t_i)\).

Root at \(x_0\) and add zero-cost arcs from \(x_q\) to all other
vertices except the root. They complete any simple \(x_0\)-to-\(x_q\)
path to an arborescence at the same cost. Conversely, nonnegative
costs bound the tree cost below by its path cost. Restricting an
arborescence preserver to the original arcs therefore preserves the
demand distances. The case \(q=0\) is trivial, and zero-cost leaves
at \(x_q\) pad the instance to \(N+p+1\) vertices.
\end{proof}

\begin{theorem}[Space lower bounds]\label{thm:bounds}
On simple digraphs with polynomially bounded nonnegative integer
costs, single-failure preservers can require \(\Omega(n^{4/3})\) arcs.
An oracle reporting from its stored state and the failed identifier
can require \(\Omega(n^{4/3}\log n)\) bits on simple digraphs with
fixed topology and costs and varying arc identifiers. With fixed
identifiers and varying costs, the reporting bounds are
\(\Omega(n^{4/3})\) bits for simple digraphs and
\(\Omega(n^{4/3}\log n)\) bits for multigraphs. These bounds apply to
full and replacement-list reporting with per-query error at most \(1/3\).
For two arc failures, exact preservers have worst-case size
\(\Theta(n^2)\). With arbitrary nonnegative integer costs, the same
size is necessary for every fixed multiplicative approximation factor.
\end{theorem}

\begin{proof}
Use the layered distance-preserver construction~\cite{coppersmith-elkin,bgpvw}.
For \(L\ge2\) take vertices \((\ell,x)\) with \(0\le\ell\le L\) and
\(0\le x<2L^2\). Put an arc of cost \(j^2\) from \((\ell,x)\) to
\((\ell+1,x+j)\) whenever both endpoints exist and \(1\le j\le L\).
The demand from \((0,x)\) to \((L,x+Lj)\) has a unique shortest
path with all increments \(j\), by strict convexity of the square.
The \(L^3\) demands indexed by \(0\le x<L^2\) and \(1\le j\le L\)
have arc-disjoint paths, since each of their arcs determines \(x,j\).
Their \(L^4\) arcs are forced in the backbone reduction, which has
\(\Theta(L^3)\) vertices.

For each forced arc, reserve a private pool of \(L\) identifiers.
Choose its identifier independently from that pool. The universe of
identifiers has polynomial size, with all other identifiers fixed.
The optimum before failure is the common zero-cost tree of the backbone
and its terminal completion. After a backbone failure, the
root-to-terminal path of any optimum reveals the identifiers on its
demand path. Applying a replacement list to the common optimum
recovers the same tree.

Let \(X_i\) be the vector of independent uniform choices revealed
by demand \(i\), with \(s\) options per arc, and let \(U\) and \(R\)
denote the oracle state and input-independent random coins.
The success guarantee and Fano's inequality give
\(H(X_i\mid U,R)\le 1+\tfrac13 L\log_2 s\).
By independence and subadditivity,
\(H(U\mid R)\ge L^3(\tfrac23 L\log_2 s-1)\).
Taking \(s=L\) gives the identifier bound.

\pagebreak
For fixed identifiers in a simple digraph, give each vertex two
clones with unit-cost arcs to it. Replace a transition to that vertex
by two arcs to its clones. Choose one of cost \(j^2\) and give the
other cost \(j^2+1\). This adds a common unit cost per transition
and encodes one bit in the leading arc of each forced transition.
In a multigraph use \(L\) parallel arcs with one of cost \(j^2\)
and all others of cost \(j^2+1\). Both constructions keep the common
zero optimum and use a fixed \(M\) exceeding all simple path costs.
Their demand paths recover the choices with \(s=2\) and \(s=L\).

For two failures, take zero-cost backbones \(u_0\to\cdots\to u_L\)
and \(v_L\to\cdots\to v_0\). Add \(u_a\to v_b\) of cost
\(2L-a-b\) for \(0\le a,b<L\). After deleting
\(u_i\to u_{i+1}\) and \(v_{j+1}\to v_j\), a surviving
\(u_0\)-to-\(v_0\) path can use only \(a\le i\) and \(b\le j\).
Its unique cheapest crossing is \(u_i\to v_j\). Complete paths to
arborescences by zero-cost arcs out of \(v_0\) as in
Theorem~\ref{thm:equiv}. All \(L^2\) crossing arcs are forced by
varying the two failures. This is the weighted replacement-path
construction of~\cite{bgpvw} with the terminal completion.
For a fixed approximation factor \(\alpha\ge1\), use crossing
costs \(K^{2L-a-b}\) for an integer \(K>\alpha\).
Every other crossing available to a root-to-terminal path costs at
least \(K\) times the optimum, so the same arcs are forced by an
\(\alpha\)-approximate preserver. These costs use \(O(n\log K)\)
bits per arc.
For the matching upper bound, retain the three cheapest arcs of
each ordered pair. After at most two failures, every discarded arc
in a surviving optimum can be replaced by a surviving retained arc
of no greater cost with the same endpoints.
\end{proof}

\begin{theorem}[Preprocessing lower bound]\label{thm:time-lower}
Under the directed \(k\)-Cycle Hypothesis~\cite[Section~5]{dalirrooyfard-williams},
the worst-case deterministic preprocessing exponent of an exact
oracle with \(O(1+t)\) replacement reporting is at least two, even
on simple digraphs with \(O(n)\) arcs and polynomially bounded
nonnegative integer costs.
\end{theorem}

\begin{proof}
Use deterministic color-coding~\cite{color-coding} for each fixed \(k\).
For a coloring with \(k\) colors, keep arcs advancing to the next
color in cyclic order. Split each vertex \(v\) of color \(1\) into a
source \(s_v\) and a terminal \(t_v\). In this layered graph a
path from \(s_v\) to \(t_v\) has exactly \(k\) unit-cost arcs and
certifies a directed \(k\)-cycle. Use a family of polylogarithmic
size that colors every \(k\)-set injectively and try all color orders.

Apply the backbone construction to all \(q\) pairs
\((s_v,t_v)\), with \(M=k+1\). At each backbone arc add a
two-arc backup through a fresh vertex, with costs \((q+2)M\) and
zero, and include the fresh vertices in the terminal completion.
The unique zero-cost optimum uses the backbone. After its \(i\)-th
arc fails, a path of cost below \((q+2)M\) must use the \(i\)-th
connector pair, so its optimum cost is \((q+1)M+k\) if the
demand is reachable. Otherwise the backup gives cost \((q+2)M\).
In either case the path contains all other backbone arcs and
completes to a tree with at most \(k+2\) replacements.
Thus the sum of the added costs in each replacement report tests
reachability in \(O(k)\) time.

For an input with \(m\) arcs, discard isolated vertices and pad
each constructed graph with zero-cost terminal leaves to
\(\Theta(m)\) vertices. It is simple with \(O(m)\) arcs.
Preprocessing in \(O(n^{2-\varepsilon})\) for a fixed
\(\varepsilon>0\) would decide directed \(k\)-Cycle for every fixed
\(k\) in \(\widetilde O(m^{2-\varepsilon})\) time, contradicting the
hypothesis.
\end{proof}

\clearpage
\noindent\textbf{Acknowledgment.}\enspace
The author used OpenAI models to formulate results, develop and review
proofs, draft the manuscript, and implement finite checks.
The source manuscripts~\cite{AF} were prepared with GPT-6 Astra Pro.

\end{document}